\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=28mm,bottom=28mm,left=30mm,right=30mm,
  headheight=15pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[bookmarksnumbered=true,colorlinks=true]{hyperref}
\definecolor{link}{RGB}{0,77,104}
\definecolor{subtle}{RGB}{67,82,94}
\hypersetup{pdftitle={Sharp weak-type constants for the Hilbert transform by interval minimization},
  pdfsubject={Real inputs, distribution functions and optimal stopping},
  linkcolor=link,citecolor=link,urlcolor=link}
\fancypagestyle{first}{\fancyhf{}%
  \fancyfoot[C]{\small\sffamily\thepage}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\HP}{\mathbb H}
\newcommand{\HH}{\mathcal H}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\pv}{p\!.\!v\!.}
\newcommand{\ContributorName}{Yoshiki Fukuoka}
\begin{document}
\thispagestyle{first}
\begin{center}
{\LARGE\bfseries Sharp weak-type constants for the Hilbert\\[3pt]
transform by interval minimization\par}
\ifx\ContributorName\empty\else\medskip{\large\ContributorName\par}\fi
\end{center}

\begin{abstract}
For real inputs and $2\le p<\infty$, the sharp distributional weak-type
$(p,p)$ constant of the Hilbert transform is the reciprocal of the minimum
$L^p(\R)$ norm of an input whose transform equals one on $(0,1)$.
The constant is the same for the line and the circle and for one-sided
and two-sided tests. On the circle the estimate also subtracts the
$p$-th power of the mean from the cost. We first transfer an exact-level
bound to a stopped walk built from a conjugate pair. Horizontal
monotonicity then allows us to reflect a one-sided value function without
doubling the cost. We give a dual minimum and numerical enclosures
for $p=3,4$. A Lean~4 formalization proves the main theorem.
\end{abstract}

\section{The constant and its normalization}\label{sec:introduction}

Use Lebesgue measure on $\R$ and probability measure $dm=d\theta/(2\pi)$
on $\T=\R/(2\pi\mathbb Z)$. Our transforms are
\[
  \HH f(x)=\frac1\pi\pv\int_{\R}\frac{f(t)}{x-t}\dd t,\qquad
  \widehat{Hf}(k)=-\ii\,\sgn(k)\widehat f(k),\quad \sgn(0)=0.
\]
All inputs in the extremal problems are real. For $M=\R,\T$ let
$H_M=\HH,H$, respectively, and let $\mu_M$ be the corresponding
measure. Define
\[
  C_{p,M}=\sup_{\substack{0\ne f\in L^p(M)\\ \lambda>0}}
   \frac{\lambda\,\mu_M\{|H_M f|>\lambda\}^{1/p}}{\norm f_p}.
\]
Write $C_{p,M}^+$ when the event is $\{H_M f>\lambda\}$.
In particular the coefficient in the distribution inequality with
$\lambda^p$ on the left is $C_{p,M}^p$.

\begin{theorem}\label{thm:main}
Let $2\le p<\infty$, $q=p/(p-1)$ and $I=(0,1)$. The four constants
$C_{p,\R}^+,C_{p,\R},C_{p,\T}^+,C_{p,\T}$ have the same value $C_p$.
With all constraints interpreted almost everywhere,
\begin{align}
 \kappa:=C_p^{-p}
    &=\min_{\substack{X\in L^p(\R)\\ \HH X=1\ \mathrm{on}\ I}}
                \norm X_p^p
      =\min_{\substack{Y\in L^p(\R)\\Y=1\ \mathrm{on}\ I}}
                \norm{\HH Y}_p^p,                                      \label{eq:primal}\\
 C_p&=\min_{\substack{g\in L^q(\R),\ g=0\ \mathrm{on}\ I^c\\ \int_I g=1}}
                \norm{\HH g}_q .                                        \label{eq:dual}
\end{align}
Each minimum has a unique optimizer. The optimizer in the first minimum
attains both weak operator norms on the line. On the circle,
\begin{equation}\label{eq:strength}
 \kappa\lambda^p m\{|Hf|>\lambda\}
 \le \int_{\T}|f|^p\dd m-\left|\int_{\T} f\dd m\right|^p
 \qquad(\lambda>0).
\end{equation}
\end{theorem}

Translation and dilation replace $I$ by any bounded interval $J$ of
positive length if the objective in \eqref{eq:primal} is divided by $|J|$.
In particular for $J=(-1,1)$ the factor is $1/2$. Formula
\eqref{eq:dual} places no sign constraint on $g$.

\paragraph{Context.}
Davis \cite{Davis} and Janakiraman \cite{Jan} give the classical sharp
weak-type results through $p=2$. Ba\~nuelos \cite[Problem 4]{Ban} asks
for the best coefficient $D_p$ in the distribution inequality on the
line for $p>2$. In his notation our variational answer for real inputs is
$D_p=1/\kappa$. For the circle see Ga\l{}\k{a}zka and Os\k{e}kowski
\cite[\S1]{GO} and Ba\~nuelos, Hormozi and Volberg
\cite[Remark 6.3]{BHV}. An estimate of $\int_S |Hf|\dd m$ in terms of
$m(S)^{1/q}\norm f_p$ gives an upper bound by testing an exceedance set.
Section~\ref{sec:dual} explains the strict gap in the corresponding
comparison on the line for $p>2$.

There are several precedents for the methods used here.
The obstacle $\one_{\{|y|\ge1\}}-a^p|x|^p$ for conformal martingales
appears in \cite[(2.4.7)]{Ban}. For polynomial tests, subharmonic
minorants and frequency separation, see
\cite[Theorem 2.1 and Lemma 2.2]{HKV}. For line and mean-zero circle
inequalities with continuous test functions see
\cite[Theorems 4.5 and 4.6]{OY}. The rational change of variables below
is a form of \cite[Lemma 1.1]{CLM}. Related use of composition and
duality to replace sets by arcs occurs in \cite[\S7]{CGR}.
A related extremal problem with a nonnegative input and a supremum norm
is studied in \cite[EP2]{Car}.

\paragraph{Strategy.}
An input whose transform equals one on an interval gives a lower bound
immediately. The issue is to bound the measure of an arbitrary two-sided
exceedance set from above by the same constant. First we transfer the
single-level test to a stopped walk with vertical increments $\pm h$.
The walk hits a unique lattice height on crossing a given threshold.
This, together with a monotonicity property in the horizontal direction,
forces an entire half-plane of contact in a one-sided recursion. We can
then reflect that recursion at a cost of just a small displacement of the
threshold. A smoothing argument recovers the circle inequality with
arbitrary real mean. The fixed-interval minima give converging upper and
lower bounds. We give numerical examples in Appendix~\ref{sec:numeric}.
A finite closed form for $C_3$ remains open in this approach.

\subsection{Elementary reductions}\label{sec:reduce}
We use the standard $L^r$ theory of the Hilbert transform,
$1<r<\infty$ \cite{Graf,Katz}. Both operators are bounded and skew
under the integral pairing of conjugate exponents. Their squares satisfy
$\HH^2=-\mathrm{Id}$ and $H^2 f=-f+\int_{\T}f\dd m$, as follows
from the multipliers and density. Write $K_p$ for an upper bound on
the line operator norm, large enough to apply to complex inputs as well.

Until the proof is complete define $\kappa$ by the first minimum in
\eqref{eq:primal}. Its feasible set is closed and affine, and contains
$-\HH\one_I$. Reflexivity and weak lower semicontinuity give a minimizer
$X_*$. Strict convexity gives uniqueness. The bound
$1\le \norm{\HH X}_p\le K_p\norm X_p$ gives $\kappa>0$.
Setting $Y=\HH X$ identifies the second minimum.
For every $0<\lambda<1$ the set $\{\HH X_*>\lambda\}$ contains $I$
up to a null set. Thus $C_{p,\R}^+\ge\kappa^{-1/p}$ by letting
$\lambda$ increase to one.

The line constant is at most the circle constant for either choice of
event. Indeed, for a real $f\in C_c^\infty(\R)$ extend its restriction
to $(-L,L)$ periodically, with $L$ larger than the radius of its support.
In these coordinates the periodic transform is
\[
 H_L f(x)=\frac1{2L}\pv\int_{-L}^L f(t)
                    \cot\frac{\pi(x-t)}{2L}\dd t.
\]
On each fixed compact set $H_Lf=\HH f+O_f(L^{-2})$, with the implied
constant also depending on the set, by the expansion of the cotangent at
zero. Multiply the circle bound by $2L$ and use Fatou's lemma on the
line, setting the event indicator to zero outside $(-L,L)$. Strict
exceedance at a point implies eventual exceedance there. Approximation
in $L^p$ and an almost everywhere convergent subsequence of the
transforms prove the assertion for arbitrary inputs. Consequently
\eqref{eq:strength} suffices to identify all four constants.

\section{Compression of an exact level}\label{sec:compression}

\begin{lemma}\label{lem:set}
If $Y\in L^p(\R)$ equals $c$ on a measurable set $S$ of finite measure,
then
\begin{equation}\label{eq:set}
     \norm{\HH Y}_p^p\ \ge\ \kappa |c|^p |S|.
\end{equation}
\end{lemma}

\begin{proof}
We may assume $c\ne0$ and $\ell=|S|>0$. First let
$S=\bigcup_{j=1}^m(a_j,b_j)$ with $a_1<b_1<a_2<\cdots<a_m<b_m$.
Put
\[
 P(z)=\prod_j(z-a_j),\qquad Q(z)=\prod_j(z-b_j),\qquad
 T(z)=\frac{P(z)}{P(z)-Q(z)}.
\]
Partial fractions and the coefficient at infinity give
\[
 \frac1{T(z)}=\sum_j\frac{d_j}{z-a_j},\qquad
 d_j=-\frac{Q(a_j)}{P'(a_j)}>0,\qquad \sum_j d_j=\ell.
\]
Positivity follows by counting the factors of each sign. Thus $T$
maps the upper half-plane to itself. On the real axis $1/T$ is strictly
decreasing between consecutive poles and takes value one at $b_j$.
It has one zero in every gap $(b_j,a_{j+1})$ and no others.
Between these zeros, including the two unbounded branches,
$T$ increases from $-\infty$ to $+\infty$. Indeed $T'(a_j)=1/d_j$
and $T(x)\sim x/\ell$ at infinity. It follows that $T^{-1}(I)=S$.

Denote the inverse branches by $t_j(u)$, indexed so $t_j(0)=a_j$.
They are the simple roots of the monic polynomial $P-u(P-Q)$.
Their sum is $\sum_j a_j+\ell u$. Differentiation and a second
partial fraction expansion yield
\begin{equation}\label{eq:push}
 \sum_j t_j'(u)=\ell,\qquad
 \frac{1}{T(z)-u}=\sum_j\frac{t_j'(u)}{z-t_j(u)} .
\end{equation}
For the second identity the residue at $t_j(u)$ is $1/T'(t_j(u))$
and both sides vanish at infinity.

The composition $Jg=g\circ T$ therefore satisfies
$\norm{Jg}_r^r=\ell\norm g_r^r$. We also have $\HH J=J\HH$.
In fact for real $g\in C_c^\infty(\R)$ and $\Imag z>0$,
substitution on each branch and \eqref{eq:push} give
\[
 \int_{\R}\frac{g(T(t))}{z-t}\dd t
       =\int_{\R}\frac{g(u)}{T(z)-u}\dd u .
\]
Here $Jg$ is smooth and compactly supported, being zero near the
poles. At real points away from the poles, $T'(x)>0$, so vertical
approach maps to nontangential approach. Taking boundary real parts
and dividing by $\pi$ proves commutation, which extends by density.

Use $J$ on $L^q$. By skewness $\HH J^*=J^*\HH$ on $L^p$. The function
\[
 Z(u)=\ell^{-1}J^*Y(u)
     =\ell^{-1}\sum_j t_j'(u)Y(t_j(u))
\]
equals $c$ on $I$. As $\norm{J^*}=\ell^{1/q}$, we obtain
$\kappa |c|^p\le\norm{\HH Z}_p^p\le\ell^{-1}\norm{\HH Y}_p^p$.
For general $S$, choose finite unions $S_j$ of the stated kind
with $|S_j\mathbin{\triangle}S|\to0$. The functions
$Y_j=Y+(c-Y)\one_{S_j}$ tend to $Y$ in $L^p$ by absolute continuity
of the integral on $S_j\setminus S$. Passing to the limit proves
\eqref{eq:set}.
\end{proof}

\section{The strip walk and a stopped exact-level inequality}\label{sec:walk}

For uniform $\theta\in\T$ set, up to null sets,
\[
  \chi(\theta)=\frac2\pi\log|\cot(\theta/2)|,\qquad
  \eps(\theta)=\sgn(\sin\theta).
\]
They are the real and imaginary boundary values of
\[
 \frac2\pi\log\frac{1+z}{1-z}
   =\frac4\pi\sum_{\substack{k\ge1\\k\ \mathrm{odd}}}\frac{z^k}{k},
   \qquad |z|<1.
\]
The logarithm is the principal branch. Square summability gives the
$L^2$ boundary values, with zero means, $H\chi=\eps$ and
$H\eps=-\chi$. Thus $\E\chi^2=\E\eps^2=1$. Reflection
$\theta\mapsto-\theta$ keeps $\chi$ fixed and reverses $\eps$, so
$\eps$ is an independent fair sign. Changing variables on $(0,\pi)$
shows that $h\chi$, $h>0$, has density
\begin{equation}\label{eq:density}
    K_h(t)=\frac{1}{2h\cosh(\pi t/(2h))}.
\end{equation}
It decreases with $|t|$ and has moments of all orders. In particular
$(\chi,\eps)$ is centered with identity covariance matrix.

Take independent copies on the product torus and set
\[
   A_k=h\sum_{j=1}^k\chi_j,\qquad B_k=h\sum_{j=1}^k\eps_j,
   \qquad A_0=B_0=0 .
\]
Stopping times refer to the filtration of the successive angles.

\begin{lemma}\label{lem:stop}
For every stopping time $\tau\le n$ and $c\in\R$,
\begin{equation}\label{eq:exact}
   \E|A_\tau|^p\ge\kappa |c|^p\Prob\{B_\tau=c\}.
\end{equation}
\end{lemma}

\begin{proof}
The case $n=0$ is immediate. On $\T^n$ the pair
$(X,Y)=(A_\tau,B_\tau)$ belongs to $L^p$ and has zero mean.
For a frequency $\nu\in\mathbb Z^n\setminus\{0\}$ let
$j=\max\{k:\nu_k\ne0\}$. Then
\begin{equation}\label{eq:lex}
    \widehat Y(\nu)=-\ii\,\sgn(\nu_j)\widehat X(\nu).
\end{equation}
Indeed, the $k$th increment carries the factor $\one_{\{\tau\ge k\}}$,
which only uses earlier angles. For $k<j$ integration in $\theta_j$
kills the term. For $k>j$ integration in $\theta_k$ does so by zero
mean. For $k=j$ the identity is $H\chi=\eps$.

Convolution with product Fej\'er kernels gives real trigonometric
polynomials $X_m,Y_m$ converging in $L^p$, still of mean zero and
satisfying \eqref{eq:lex}. For $t\in I$ and positive integers $N$ put
\[
 \Theta_N(t)=2\pi(Nt,N^2t,\ldots,N^nt)\pmod{2\pi}.
\]
On $\R$ define $X_{m,N}=\one_I(X_m\circ\Theta_N)$, extended by zero,
and define $Y_{m,N}$ in the same way. The image of $dt$ on $I$ under
$\Theta_N$ tends weakly to Haar probability on $\T^n$. For a fixed
nonzero $\nu$, the integer $L_N=\sum_k\nu_k N^k$ is eventually
nonzero, so the corresponding character averages to zero. Uniform
approximation gives the assertion for all continuous tests. Thus for
fixed $m$,
\begin{equation}\label{eq:limit}
  \norm{X_{m,N}}_p\longrightarrow\norm{X_m}_p,\qquad
  \norm{\HH Y_{m,N}+X_{m,N}}_p\longrightarrow0.
\end{equation}
To see the second limit, approximate $\one_I$ in $L^p(\R)$ by a
Schwartz function $b$ of compact Fourier support. Such approximations
follow by smooth frequency truncation after approximation by a smooth
compactly supported function. The modulated $b(t)e^{2\pi\ii L_Nt}$
eventually has Fourier support of sign $\sgn(\nu_j)$, since
$|L_N|\to\infty$. Its transform is multiplication by
$-\ii\,\sgn(\nu_j)$. Returning to $\one_I$ costs at most
$(K_p+1)\norm{\one_I-b}_p$ per unit character. Apply \eqref{eq:lex}
and sum over the finite spectrum. This use of the multiplier takes
place in the complexification.

To retain mass at a level, take $\eta>0$ and set
$S_{m,N}=\{t\in I:|Y_{m,N}(t)-c|<\eta\}$. Change $Y_{m,N}$ on
this set to the constant $c$. The $L^p$ change is at most $\eta$.
Lemma~\ref{lem:set} gives
\[
   \kappa^{1/p}|c|\,|S_{m,N}|^{1/p}
      \le \norm{\HH Y_{m,N}}_p + K_p\eta .
\]
The preimage of $(c-\eta,c+\eta)$ under $Y_m$ is open. The lower
limit inequality for open sets under weak convergence, together with
\eqref{eq:limit}, gives
\[
  \kappa^{1/p}|c|\,\Prob\{|Y_m-c|<\eta\}^{1/p}
       \le \norm{X_m}_p+K_p\eta .
\]
Apply the same open-set inequality to the laws of $Y_m\to Y$ and use
$X_m\to X$ in $L^p$. The event $\{Y=c\}$ lies in every such
neighborhood. Letting $\eta\downarrow0$ proves \eqref{eq:exact}.
\end{proof}

\section{From one level to both tails}\label{sec:discrete}
Let $a(x)=|x|^p$, also viewed as a function on the plane. Write
\[
 P_h F(x,y)=\E F(x+h\chi,y+h\eps),\qquad
 D_h(x)=P_h a(x,y)-a(x).
\]
For a Borel reward $r\colon\R\to[0,\kappa]$ define
\begin{equation}\label{eq:rec}
 \begin{split}
  V^r_0(x,y)&=r(y),\\
  V^r_{n+1}(x,y)&=\max\{r(y),P_h V^r_n(x,y)-D_h(x)\}.
 \end{split}
\end{equation}
The following proposition isolates the main discrete implication.
Only the case $c\ge1$ of \eqref{eq:exact}, with $c^p$ replaced by one,
will be needed.

\begin{proposition}\label{prop:barrier}
Assume that, for every finite horizon and every Borel stopping rule
depending on the current position and the remaining horizon,
\begin{equation}\label{eq:input}
  \E\big[\kappa\one_{\{B_\tau=c\}}-a(A_\tau)\big]\le0
     \qquad\text{for each }c\ge1.
\end{equation}
For each $s\ge h>0$ there is a Borel function $U_h$ on the plane such that
\begin{equation}\label{eq:barrier}
 \begin{aligned}
 a(x)-\kappa&\le U_h(x,y)\le a(x),\qquad &U_h&\le P_hU_h,\\
 U_h(x,y)&=a(x) &&(|y|\le s),\\
 U_h(x,y)&=a(x)-\kappa &&(|y|\ge1+s).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We give the details of the recursion, the comparison and the reflection.

\paragraph{Bounded values and stopping.}
By Jensen's inequality $D_h\ge0$. Induction gives
$0\le V^r_n\le\kappa$, and $V^r_n$ increases with $n$ by positivity of
$P_h$. All values are Borel by integration against the fixed increment
law. With $m$ moves remaining, stop if $V^r_m(x,y)=r(y)$ and otherwise
continue. This rule stops at the latest at $m=0$. Its expected terminal
reward minus terminal cost from $(x,y)$ with horizon $n$ is
\begin{equation}\label{eq:greedy}
             V^r_n(x,y)-a(x).
\end{equation}
Indeed, on continuing, the conditional expectation with one fewer
move gives $P_h(V^r_{n-1}-a)$, precisely the continuation value in
\eqref{eq:rec} minus $a(x)$. All expectations exist since the horizon
is finite and the increments have all moments. The same induction
bounds the payoff of any rule from above. In particular, with
$r_c(y)=\kappa\one_{\{y=c\}}$, \eqref{eq:input} implies
\begin{equation}\label{eq:origin}
              V^{r_c}_n(0,0)=0\qquad(c\ge1).
\end{equation}

\paragraph{Horizontal order.}
For $p\ge2$ the cost $D_h$ is even and nondecreasing with $|x|$.
Indeed, for $x,t\ge0$,
\[
 \frac{d}{dx}\big(a(x+t)+a(x-t)-2a(x)\big)
    =\int_0^t \big(a''(x+u)-a''(x-u)\big)\dd u\ \ge0.
\]
For $p=2$ the second derivative is constant. For $p>2$ it is
$p(p-1)|x|^{p-2}$. The difference on the left before differentiation
is even in $x$ and $t$. Average it against $K_h$ and divide by two.

Convolution with $K_h$ preserves the reverse order for a bounded
nonnegative profile $f$ decreasing with $|x|$. To see this directly,
fix $|x|\le |z|$ and pair $t$ with $t'=-x-z-t$. Twice the difference
between the averages at $x$ and $z$ is
\[
  \int_{\R}\big(K_h(t)-K_h(t')\big)
            \big(f(x+t)-f(z+t)\big)\dd t.
\]
The product is nonnegative, since
\[
   \big((t')^2-t^2\big)\big((z+t)^2-(x+t)^2\big)
       =(z^2-x^2)(x+z+2t)^2\ge0,
\]
and a tie in either distance makes the corresponding factor zero.
Independence of the sign makes $P_h$ the average of two such convolutions
at heights $y\pm h$. It follows from \eqref{eq:rec} by induction that
every $V^r_n(x,y)$ is even and nonincreasing with $|x|$.

\paragraph{A comparison on translated grids.}
Put $r_+(y)=\kappa\one_{\{y\ge1\}}$ and write $V_n=V^{r_+}_n$.
Fix $y\le0$, and let
\[
   m=\left\lceil\frac{1-y}{h}\right\rceil,\qquad
   c=mh,\qquad L=y+c.
\]
Thus $c\ge1$ and $L-h<1\le L$. For all $n,k\ge0$ and $x\in\R$ we have
\begin{equation}\label{eq:grid}
    V_n(x,L-kh)\le V^{r_c}_n(x,c-kh).
\end{equation}
At $k=0$ both sides equal $\kappa$. At $k>0$ both immediate rewards
are zero, giving the comparison at horizon zero. The induction step
at such a $k$ uses the two neighbors $k-1,k+1$, the same horizontal
averaging and the same cost. Set $k=m$ and $x=0$ in \eqref{eq:grid}.
By \eqref{eq:origin} and the horizontal order,
\begin{equation}\label{eq:zero}
           0\le V_n(x,y)\le V_n(0,y)=0\qquad(y\le0).
\end{equation}

\paragraph{Reflection.}
Let $V=\lim_n V_n$. Monotone convergence in \eqref{eq:rec} gives
\[
 0\le V\le\kappa,\qquad P_hV\le V+D_h,\qquad
 V=0\ (y\le0),\qquad V=\kappa\ (y\ge1).
\]
Define $W(x,y)=V(x,|y|-s)$. For $y\ge-s$ one has
$W(x,y)=V(x,y-s)$, since for $-s\le y<0$ both values vanish.
If $y\ge0$, all three heights $y,y+h,y-h$ lie in this region because
$s\ge h$. Consequently
\[
    P_h W(x,y)=P_h V(x,y-s)\le W(x,y)+D_h(x).
\]
The estimate holds for $y<0$ by reflection and the symmetry of the
independent sign. This argument charges the cost only once. Taking
$U_h=a-W$ gives \eqref{eq:barrier}.
\end{proof}

\section{Passage to analytic polynomials}\label{sec:limit}

Lemma~\ref{lem:stop} implies \eqref{eq:input} at every $h>0$.
For $0<h<1$ choose
\[
       s=\delta=h^{1/4}.
\]
The freedom to take $s$ larger than one step lets us smooth entirely
inside the region of contact at height zero. Let $\rho$ be a nonnegative
radial $C_c^\infty$ function in the open unit disk with integral one.
Put $\rho_\delta(z)=\delta^{-2}\rho(z/\delta)$ and
$u=U_h*\rho_\delta$. Here $\mathbb C$ is identified with $\R^2$.
By \eqref{eq:barrier}, Fubini and translation invariance, $u\le P_hu$.
The polynomial growth in \eqref{eq:barrier} and the finite moments
justify these interchanges.

On the real axis Jensen gives $u(x,0)\ge a(x)$ since the mollifier
is centered. On $|z|\le R$, with $z=x+\ii y$, we have
\begin{equation}\label{eq:smooth}
 u(x,y)\le a(x)+O_{R,p}(\delta)-\kappa\one_{\{|y|\ge 1+2\delta\}} .
\end{equation}
This follows from the local Lipschitz bound for $a$ and the exterior
identity in \eqref{eq:barrier}. To control the Laplacian, move the
three derivatives onto the mollifier. On the whole plane,
\[
       \norm{D^3u(x,y)}\le C\delta^{-3}(1+|x|^p),
\]
where constants may depend on $p,\kappa,\rho$. Write $Z=(\chi,\eps)$.
The error in the quadratic Taylor expansion from $z$ to $z+hZ$,
for $|z|\le R$, is bounded by
$C_R h^3\delta^{-3}|Z|^3(1+|Z|^p)$. Taking expectations and using the
mean and covariance gives
\[
    0\le P_hu-u=\tfrac12 h^2\Delta u+O_R(h^3\delta^{-3}).
\]
Thus $\Delta u\ge -C_R\delta$ on the disk, as $h\delta^{-3}=\delta$.
For a suitable $M_R$ independent of $h$, the function
$v(z)=u(z)+M_R\delta|z|^2$ is subharmonic there.

For a real trigonometric polynomial $f$ and $\lambda>0$ let $G$ be
the analytic polynomial with boundary values $(f+\ii Hf)/\lambda$.
Its constant term is the real number $\int f\dd m/\lambda$.
Choose $R$ so the image of the closed unit disk lies strictly inside
the disk of radius $R$. The function $v\circ G$ is subharmonic since
its Laplacian is $(\Delta v)\circ G\,|G'|^2$. Applying the mean inequality
at zero, and then \eqref{eq:smooth}, yields
\[
 \left|\int_{\T} f\dd m\right|^p
   \le \int_{\T}|f|^p\dd m
      -\kappa\lambda^p m\{|Hf|\ge \lambda(1+2\delta)\}
      +O_{R,p,\lambda}(\delta).
\]
As $h\downarrow0$ these events increase to $\{|Hf|>\lambda\}$.
This proves \eqref{eq:strength} for real trigonometric polynomials.
Approximate in $L^p$, pass to an almost everywhere convergent
subsequence of the transforms and use Fatou's lemma. The means converge
as well. Section~\ref{sec:reduce} now gives \eqref{eq:primal} and the
four equal constants. For the fixed input $X_*$ on the line,
$\lambda\uparrow1$ gives the norm from below. This is attainment of
the operator norm by an input, with a supremum over thresholds.

\section{Duality and comparison with local integral estimates}\label{sec:dual}

For any $g$ as in \eqref{eq:dual}, skewness and H\"older's inequality
give
\begin{equation}\label{eq:holder}
   1=\int_{\R} g\,\HH X_*=-\int_{\R} X_*\,\HH g
       \le\kappa^{1/p}\norm{\HH g}_q .
\end{equation}
Conversely let $F=|X_*|^{p-2}X_*$ and $G_0=\HH F$. For every
$v\in L^p(\R)$ vanishing on $I$, the line $X_*-t\HH v$ stays feasible.
Differentiation at zero gives $0=-\int F\HH v=\int G_0 v$, so $G_0$
vanishes off $I$. With $Y_*=\HH X_*$ we obtain
\[
 \int_I G_0=\int_{\R}Y_*\HH F=-\int_{\R}(\HH Y_*)F
       =\int_{\R}X_* F=\kappa.
\]
Thus $g_*=G_0/\kappa$ is feasible and
$\norm{\HH g_*}_q=\kappa^{1/q}/\kappa=\kappa^{-1/p}$.
Injectivity of $\HH$ and strict convexity give uniqueness.
This completes the proof of Theorem~\ref{thm:main}.

At $p=2$ Plancherel gives $Y_*=\one_I$ and $C_2=1$. For general
$p\ge2$ the two minima yield an approximation procedure. In the second
problem of \eqref{eq:primal}, approximate $Y_*$ off $I$ by compactly
supported rational step functions, keeping its value one on $I$.
In \eqref{eq:dual} use rational step functions supported on $I$ and
correct their integral by a constant on $I$. Rational endpoints suffice.
By density and boundedness of $\HH$, the running best lower and upper
bounds from these two enumerations converge to $C_p$.

\begin{corollary}\label{cor:gap}
For $p>2$ the sharp distributional constant is strictly smaller than
the sharp constant in the line estimate
$\int_S|\HH f|\le M_p \norm f_p |S|^{1/q}$. In fact
\[
 C_p<M_p=\norm{\HH\one_I}_q
     =\left(\frac{4\Gamma(q+1)}{\pi^q}
               \sum_{k=0}^\infty (2k+1)^{-q}\right)^{1/q}.
\]
\end{corollary}

\begin{proof}
For $M_p$ use \cite[Main Theorem 1.1]{Ose} in dimension one.
For the norm see \cite[Lemma 1.2]{CLM}. Indeed,
$\HH\one_I(x)=\pi^{-1}\log|x/(x-1)|$. Setting
$t=|\log|x/(x-1)||$ gives the sum of the two densities
$2e^{-t}/(1-e^{-t})^2$ and $2e^{-t}/(1+e^{-t})^2$ on $t>0$,
from outside and inside $I$. Their sum is
$4\sum_{j\ge1,\ j\ \mathrm{odd}}j e^{-jt}$, which gives the formula.

If $g=\one_I$ were optimal in \eqref{eq:dual}, uniqueness and
$\HH g_*=-F/\kappa$ would give
$|X_*|^{p-1}=\kappa|\HH\one_I|$ almost everywhere. For $x=1/2+h$,
$0<h<1/4$, cancellation on the largest symmetric interval about $x$
leaves
\[
 2h\le\pi\HH\one_I(x)=\int_0^{2h}\frac{\dd t}{x-t}\le8h.
\]
On the other hand $X_*=-\HH\one_I-\HH W$, $W=Y_*-\one_I$.
Since $W=0$ on $I$, subtracting the kernels gives
\[
 |\HH W(x)-\HH W(1/2)|
 \le\frac{4h}{\pi}\int_{I^c}\frac{|W(t)|}{|1/2-t|}\dd t=O(h)
\]
by H\"older's inequality. Thus $X_*(x)$ differs from a constant by
$O(h)$ almost everywhere. The upper bound forces this constant to be
zero. The lower bound would then give $2\kappa h/\pi\le O(h^{p-1})$
along a sequence tending to zero, impossible for $p>2$.
\end{proof}

\appendix
\section{Enclosures from explicit tests}\label{sec:numeric}
This appendix gives a reproducible numerical application. Theorem~\ref{thm:main}
is independent of all computations here. With the coefficients and
ball-arithmetic checks specified below, the resulting bounds are
\begin{equation}\label{eq:num}
 \begin{gathered}
 C_3>1.357101590303850614628222255088696775792,\\
 C_3<1.357101590303850614628222255088696775794,\\
 1.7971904588422607<C_4<1.7971904588482957.
 \end{gathered}
\end{equation}
The decimal endpoints are rational numbers.

\subsection{Primal and dual functions}
Take $p=3,4$, $n=p-1$, $q=p/n$, $E=(-1,1)$ and $d\mu=dx/2$.
In this normalization the dual input has $\int_E g\dd\mu=1$
and both norms are taken with respect to $\mu$. The file
\code{anc/coefficients.json} specifies polynomials $P,Q,R$ in ascending
degrees. Divide the integers for $p=3,4$ by $10^{75},10^{11}$,
respectively. The list for $R$ starts at degree one, and an absent
list denotes zero. Thus $P(0)=1$, $R(0)=0$ and for $p=4$ we have
$R=0$.

For $\Imag z>0$ set $w=w(z)=\pi^{-1}\log((z-1)/(z+1))$, so
$0<\Imag w<1$. Write $v=(w(w-2\ii))^{1/n}$,
$\psi_b(w)=w^2/(b^2+w^2)$. Use principal branches and define
\begin{align*}
 A(w)&=\ii+(w-\ii)P\big(v/(1+v)\big),\\
 B(w)&=w Q(\psi_2(w))+\ii\big\{\log(1-\ii w)R(\psi_3(w+\ii))
                         -\log(1+\ii w)R(\psi_3(w-\ii))\big\}.
\end{align*}
The logarithm arguments and $w(w-2\ii)$ have positive real part
in the strip, and the denominators do not vanish there. At $w=\ii$
the logarithmic boundary singularity is canceled by the zero of $R$
at zero. At $z=\pm1$ both compositions grow at most logarithmically.
At infinity, $w\sim -2/(\pi z)$, $A(w)=O(|w|^{1/n})$ and
$B(w)=O(|w|)$. These estimates give $A\circ w\in H^p(\HP)$ and
$B\circ w\in H^q(\HP)$ for the upper half-plane $\HP$.
Indeed the $p$-th and $q$-th powers on horizontal lines are bounded
at large $|x|$ by a constant times $|x|^{-q}$ and near the endpoints
by integrable powers of $1+|\log |x\mp1||$. The remaining part at
bounded $x$ is uniformly bounded away from the endpoints.

Let $X,Y$ be the real boundary parts of these two compositions,
respectively. By the Hardy space boundary correspondence
\cite{Graf}, their imaginary parts are $\HH X,\HH Y$. Equivalently
one can close the Cauchy integral in the upper half-plane, indenting
at the two logarithmic ends and taking boundary limits elsewhere.
On the top edge of the strip $v=(1+(\Real w)^2)^{1/n}$ and
$\Imag A=1$, so $\HH X=1$ on $E$. On the bottom edge $B$ is real,
so $\HH Y=0$ off $E$. From the Poisson formula and $w(\ii r)\sim
2\ii/(\pi r)$ we find
\[
 b_0:=\int_E\HH Y\dd\mu
  =\lim_{r\to\infty}\frac{\pi r}{2}\Imag B(w(\ii r))
  = B'(0)=Q(0)+2R(-1/8)>0 .
\]
The last inequality is checked on the supplied coefficients. The dual
test $g=\HH Y/b_0$ and the primal test $X$ therefore give
\begin{equation}\label{eq:numtest}
 \left(\int_{\R}|X|^p\dd\mu\right)^{-1/p}
 \le C_p\le b_0^{-1}\left(\int_{\R}|Y|^q\dd\mu\right)^{1/q}.
\end{equation}

\subsection{Real integrals and tails}
Put $u=t^n$, $s=u/\pi$, $a=u/2$ and
$X_j=\Real A(s+j\ii),\ Y_j=\Real B(s+j\ii)$ for $j=0,1$.
Both real boundary functions are odd, as follows by replacing $w$
by $-\bar w$. On the two parts of the negative half-line the absolute
value of the original coordinate is $\coth a$ and $\tanh a$,
respectively. Define
\[
 x_0=X_0/t,\enspace y_0=Y_0/t^n,\enspace x_1=X_1,\enspace y_1=Y_1,\quad
 w_0=2n(a/\sinh a)^2,\quad w_1=\frac{nt^{n-1}}{2\cosh^2 a}.
\]
Since $nq=p=n+1$, substitution gives
\[
 \int_{\R}|X|^p\dd\mu=\sum_{j=0}^1\int_0^\infty w_j|x_j|^p\dd t,\qquad
 \int_{\R}|Y|^q\dd\mu=\sum_{j=0}^1\int_0^\infty w_j|y_j|^q\dd t .
\]
In particular the real part of $\log(\ii s)$ drops out of $Y_1$.
The formulas used for $s>0$ are
\begin{align*}
 Y_0&=sQ(\psi_2(s))-2\Imag\big[\log(1-\ii s)R(\psi_3(s+\ii))\big],\\
 Y_1&=\Real\big[(s+\ii)Q(\psi_2(s+\ii))\big]
     -\Imag\big[\log(2-\ii s)R(\psi_3(s+2\ii))\big]
     +\tfrac\pi2 R(\psi_3(s)).
\end{align*}

For $p=3$ take $T=22,M=10^{38}$, and for $p=4$ take $T=6,M=10^7$.
The sum of the absolute coefficients of each polynomial is at most $M$
by integer arithmetic. For $u\ge A_0:=T^n$ every polynomial argument
has modulus at most one, each logarithm has modulus at most $2u$,
and $|X_j|,|Y_j|\le5Mu$. In the $u$ variable the original Jacobians
are at most $4e^{-u}$ on this tail. Integrating $8(5Mu)^pe^{-u}$
bounds the missing tail in each of the two integrals by
\begin{equation}\label{eq:tail}
       L=8(5M)^p e^{-A_0}\sum_{k=0}^p\frac{p!}{k!}A_0^k .
\end{equation}

\subsection{Analytic disks for the Taylor bounds}
For $0\le c\le T$ set $r=\max(1,c)/12$. The six factors $x_j,y_j,w_j$
extend holomorphically to a neighborhood of $|t-c|\le r$, with moduli
at most $10^{75}$ there. This claim precedes taking any fractional
power of an absolute value. In checking it, the real part of a function
$F$ on the real axis is continued as $(F(t)+\overline{F(\bar t)})/2$,
and the imaginary part by the corresponding difference divided by
$2\ii$.

If $c\le1$, then $|t|\le13/12$, $|s|<0.41$, $|a|<0.64$. On the lower
edge write $v=tk$ with $k=((s-2\ii)/\pi)^{1/n}$. Then $|k|<1$,
$\Real k>0$ and $\Real(1+tk)\ge5/6$ since $\Real t\ge-1/12$ and
$|\Imag t|\le1/12$. With $P_1(z)=(P(z)-1)/z$, $x_0$ extends from
the real part of
\[
     t^{n-1}/\pi+(s-\ii)\frac{k}{1+tk}
                        P_1\big(tk/(1+tk)\big).
\]
The quotient $\log(1-\ii s)/s$ in $y_0$ has a removable singularity
and modulus at most $(1-|s|)^{-1}$. On the upper edge $1+s^2$ has
positive real part. The arguments $\psi_2(s+j\ii)$ for $|j|\le1$ and
$\psi_3(s+j\ii)$ for $|j|\le2$ have modulus less than two by
$|s+j\ii|\le0.41+|j|$. Both $\cosh a$ and $\sinh(a)/a$ differ from
one by less than $1/4$ by their power series.

If $c\ge1$, then $11/12\le|t|\le13T/12$ and
$|\arg s|\le3\arcsin(1/12)$. Hence $u_0=\Real s>0.23$,
$|\Imag s|\le0.26u_0$ and $|s|<200$. The bound
\[
 \Real((s+j\ii)^2)\ge u_0^2-(0.26u_0+|j|)^2
      \ge -j^2/(1-0.26^2)
\]
gives modulus at most one for the rational arguments just listed,
by comparing squared numerator and denominator moduli. The product
$tk$ has positive real part since $|\arg t|+\pi/(2n)<\pi/2$, as does
$1+s^2$. The arguments of the logarithms in the formulas for $Y_j$
have imaginary parts of magnitude greater than $0.23$, so their
logarithms are analytic and have modulus below ten. Both hyperbolic
denominators have modulus at least $\sinh(\Real a)>0.3$.

In both cases all polynomial arguments have modulus at most two, and
the degrees are at most $83$. The bound $2^{83}10^{38}$ for the
polynomials, including $P_1$, suffices. The preceding estimates bound
the elementary coefficients multiplying them after removal of the
singularities by $10^4$ each, with at most four terms per factor.
The weights have modulus below $10^8$ by the same bounds and $|t|<24$.
This proves the asserted common bound.

\subsection{Interval checks}
The program \code{anc/series\_check.py} uses Arb ball arithmetic
\cite{Arb} via \code{python-flint} 0.6.0, with 530 bits of precision
and $N=180$ Taylor coefficients by default. Each interval $[c-d,c+d]$
arises by bisection of $[0,T]$, with $108d\le\max(1,c)$ before
evaluation. Expand any of the six factors as
$f(c+dz)=\sum_{k\ge0}a_k z^k$. For $|z|\le3$, Cauchy's estimate
on the preceding disk gives
\[
 |f(c+dz)-a_0|\le
  D_f:=\sum_{k=1}^{N-1}|a_k|3^k+
      10^{75}\frac{(3d/r)^N}{1-3d/r},\qquad L_f=|a_0|+D_f .
\]
For $f=x_j$ or $y_j$ put $e=p$ or $q$, respectively. When
$\sigma a_0>D_f$ for a sign $\sigma$, the function
$w_j(c+dz)(\sigma f(c+dz))^e$ is holomorphic on $|z|\le3$ and
bounded by $M_f=L_{w_j} L_f^e$. Its values on $[-1,1]$ agree with
the desired integrand. Integrate the even coefficients $b_k$ of this
product with the enclosure
\[
  2d\sum_{\substack{0\le k<N\\ k\ \mathrm{even}}}\frac{b_k}{k+1}
      \ \pm\ 3d M_f\,3^{-N},
\]
using the geometric tail of Cauchy's estimates on the disk of radius
three. If the sign test fails, bisect again unless $2dM_f<10^{-52}$.
In that case use the real enclosure $[0,2dM_f]$ without a fractional
power of a possibly vanishing analytic function.

Writing $J,D$ for the two integrals restricted to $0\le t\le T$,
the program compares $(J+L)^{-1/p}$ and $(D+L)^{1/q}/b_0$ with
the two rational endpoints for each $p$ in \eqref{eq:num}.
Run \code{python series\_check.py 3} and \code{python series\_check.py 4}
in \code{anc/}. The default runs use $467$ and $334$ final subintervals,
respectively. These enclosures depend on the ball arithmetic implementation.

\section{An alternative proof and the Lean project}\label{sec:formal}

The Lean theorems \code{circle\_level\_iff}, \code{circle\_one\_iff\_two}
and \code{circle\_equivalence} give the following equivalent conditions
for each $p\ge2$ and $\kappa\ge0$. Use real $X\in L^p(\T)$ and $Y=HX$.
The relation \code{CircleHilbert} is the multiplier identity
$\widehat Y(k)=-\ii\,\sgn(k)\widehat X(k)$, using the Fourier coefficients
on $(0,2\pi]$ from mathlib.
\begin{enumerate}
\item The one-sided bound $\kappa\lambda^p m\{Y>\lambda\}\le\int |X|^p
\dd m$ holds for every $\lambda>0$.
\item The same bound holds with $|Y|$ in the event.
\item The latter bound holds with $|\int X\dd m|^p$ subtracted from the
right-hand side.
\item For every $\delta>0$ there exists $\eta>0$ such that for every
entire $G$ with $G(0)=0$,
\begin{equation}\label{eq:near}
  \kappa m\{|\Imag G-1|<\eta\}\le\int |\Real G|^p\dd m + \delta .
\end{equation}
\item Every $X$ with $\int X\dd m=0$ satisfies
$\kappa\,m\{Y=1\}\le\int|X|^p\dd m$.
\end{enumerate}
Indeed, (3) implies (2), which implies (1). The latter implies (5) by
letting $\lambda\uparrow1$. For (1) to (4), take
$\lambda=1-\eta$ with $0<\eta<1$ and
$\kappa(1-\lambda^p)\le\delta$. This implication needs only the tests
$G(0)=0$. The proof of (4) to (3) in Lean uses a different route to
\eqref{eq:input} from the one in Section~\ref{sec:walk}.

\paragraph{An additional angle.}
Say that a continuous $F$ on the plane passes the test if
$\int F(G)\dd m\le\delta$ for all entire $G$ based at zero. Given an
entire $J$ with $J(0)=0$ and a real trigonometric polynomial $b$ on
the circle, take $N$ larger than the degree of $b$. For fixed $w$ of
modulus one, the function
\[
             G(z)+b(z)J(wz^N)
\]
extends across zero with value zero. Indeed $z^{N-1}b(z)$ extends as a
polynomial and $J(\zeta)/\zeta$ extends to an entire function. Average
the test in $w$ and use rotational invariance to remove $z^N$ from the
second argument. Thus
\[
   \iint F(G(z)+b(z)J(w))\dd m(w)\dd m(z)\le\delta.
\]
By uniform approximation this works for any continuous real amplitude.
Taking continuous amplitudes converging to the indicator of the set
where the second option is better shows that
\[
       u\longmapsto\max\Big\{F(u),\,\int F(u+J(w))\dd m(w)\Big\}
\]
passes the test as well. One may take the gain multiplied by a positive
integer and clipped to $[0,1]$. All limits so far are bounded on compact
sets.

\paragraph{Passage to the strip.}
Assume $-a\le F\le\kappa$. Take the centered Taylor approximants of
$J_h(rw)$, where $J_h(w)=(2h/\pi)\log((1-w)/(1+w))$, $0<r<1$.
Choose the uniform errors to tend to zero as $r\uparrow1$.
The parametrization $\theta(t)=2\arctan(\exp(\pi t/(2h)))$ gives
$J_h(e^{\pm\ii\theta(t)})=t\mp\ii h$ and $\theta'(t)=\pi K_h(t)$.
Moreover $|\Real J_h(rw)|\le|\Real J_h(w)|$ on the unit circle away
from $\pm1$. This follows from
$|1\pm rw|^2=(1-r)^2+r|1\pm w|^2$ by taking the ratio. The resulting
dominating function for fixed $u$ is $C_u(1+|t|^p)K_h(t)$, with $C_u$
locally bounded. Thus $\max(F,P_hF)$ is continuous, lies between
$-a$ and $\kappa$, and passes the test. The outer maximum is bounded
below by $F$ throughout the limiting argument.

For each $c\ge1$ start with
\[
 F(x+\ii y)=\kappa\max\{0,1-|y/c-1|/\eta\}-a(x).
\]
It passes the test by applying \eqref{eq:near} to $G/c$. After $n$
improvements its value at zero dominates every payoff in \eqref{eq:input}
of horizon $n$. The zero function as test gives an upper bound of
$\delta$. Let $\delta\downarrow0$ to get \eqref{eq:input}, and use
Sections~\ref{sec:discrete} and \ref{sec:limit} to conclude.

\paragraph{From equality to a narrow band.}
For (5) to (4) put $X+\ii Y=G$ on the circle and
$S=\{|Y-1|<\eta\}$. If $b=(1-Y)\one_S$ and $\bar b=\int b\dd m$, then
\[
         (X-Hb,\ Y+b-\bar b)
\]
is a pair of mean zero whose second coordinate equals $1-\bar b$ on $S$.
For $0<\eta<1$ scaling (5) and using any strong bound $B_p$ for $H$ gives
\[
   (\kappa m(S))^{1/p}(1-\eta)\le\norm X_p+B_p\eta .
\]
Since $(\kappa m(S))^{1/p}\le\kappa^{1/p}$, uniform continuity of the
$p$-th power on $[0,\kappa^{1/p}]$ gives \eqref{eq:near}.

\paragraph{The analytic graph.}
The formal proof first works with \code{CirclePair}, the closure in both
$L^p$ coordinates of $(\Real G,\Imag G)$ for entire $G$ with real
$G(0)$. For clarity we outline the strong estimate in the code.
Set $s=p/2-1$, $L=100(s+1)^2$ and
\[
       B(z)=L(\Real z)^2|z|^{2s}-|z|^{2s+2}.
\]
Off the origin, $\Delta B(z)=
(2L-4(s+1)^2)|z|^{2s}+4Ls(s+2)(\Real z)^2|z|^{2s-2}>0$.
The code builds local lower harmonic supports directly using
Bernoulli's inequality. The function $B(z)+\epsilon|z|$ also has a
support at zero for every $\epsilon>0$. To get the circle mean inequality
after composing with $G$, approximate the boundary data uniformly by
real parts of entire functions, subtract these harmonic functions and
apply the maximum principle. Let $\epsilon\downarrow0$. Since $B$ is
nonnegative on the real axis and
$2 B(z)+|\Imag z|^p\le (2L)^{p/2}|\Real z|^p$,
we may take $B_p=\sqrt{2L}$.

This argument makes the second coordinates Cauchy whenever the first
are. Density in the first coordinate follows from continuous approximation
for the image of angular measure on the circle and Stone--Weierstrass.
For $n\ge1$, averaging $G(z)z^n$ gives zero, hence the required
multiplier at negative frequencies. Conjugation gives the positive
frequencies and the center determines the constant mode. The identities
pass to the limit in $L^p$. Conversely, the output is unique by
Parseval since $p\ge2$. Thus the two descriptions give the same graph.

\paragraph{The line and the principal value.}
For $s>0$ put
\[
 z_s(x)=e^{\ii(\pi+2\arctan(sx))}=1-\frac{2}{1-\ii sx},\qquad
 w_s(x)=\frac{1-\Real z_s(x)}2=\frac{1}{1+s^2x^2}.
\]
Then $w_s(x)\dd x=(\pi/s)\dd m(z_s(x))$. Take the traces
$P(z_1(x))$ of functions complex differentiable at each point of the
closed disk with $P(1)=0$. These traces are $O(1/|x|)$ at infinity.
Translation preserves this class since it acts by disk automorphisms
fixing $1$.

Here is the normalization check in \code{Line.Regular.pv}. Write
$X+\ii Y=P(z_1)$ and let $D(z)$ be half the difference of the two
divided differences of $P$ based at $1$ and $-1$, in that order.
Interpolation gives $P(z)=(z^2-1)D(z)+(1-z)P(-1)/2$. For $t\ne0$,
writing $z=z_1(t)$,
\[
 -\frac{X(t)}t=w_1(t)\Big(\Real(4\ii zD(z))+Y(0)\Big)
                -w_1(t)\frac{X(0)}t .
\]
The term involving $D$ integrates to zero by the analytic mean value
theorem. The last term is odd and integrable on $|t|>\eta$ for each
$\eta>0$. Thus $\pi^{-1}\int_{|t|>\eta}-X(x+t)/t\,\dd t\to Y(x)$
at every $x$, by translation.

To use a circle estimate express the same trace with respect to $z_s$.
The value at the new center is $P((1-s)/(1+s))\to0$ as $s\downarrow0$.
Subtract its imaginary part from the output, multiply the estimate by
$\pi/s$ and apply Fatou's lemma. This proves the strong and weak
estimates on these traces.

The real parts are dense. For compactly supported continuous $X$,
$X(x)/w_1(x)$ is bounded and can be approximated in angular $L^p$
by real parts of entire functions $G$. To multiply by
$w=(1-\Real z)/2$ on the circle, use
\[
 -\frac{(1-z)^2}4\,\frac{G(z)-G(0)}z+\Real G(0)\frac{1-z}2 .
\]
This vanishes at $1$ and has real part $w\Real G$ on the circle.
For $G(0)=0$ its imaginary part is also $w\Imag G$. The cost
of either weighted coordinate on the line, at scale $s$, is bounded
by $\pi/s$ times the original angular cost since $w^p\le w$.
Consequently the closure in both coordinates is the graph of the
$L^p$ extension of the principal value on this dense domain.
The theorem \code{circle\_to\_line} transfers condition (5) to a
two-sided line estimate for this extension. Below we verify pointwise convergence
almost everywhere on the full space.

\paragraph{From a line interval to a circle band.}
For the converse we compress an angular set in
\code{IntervalBound.to\_near}. Assume every input whose transform
equals $1$ on $(-1,1)$ has cost at least $2\kappa$. Fix $0\le k<\kappa$.
We first prove that for some $0<\eta<1$ and $b>0$, every entire $G$
with $G(0)=0$ satisfies
\begin{equation}\label{eq:small-band}
 S=\{|\Imag G-1|<\eta\},\quad \alpha=m(S)<b
 \quad\Longrightarrow\quad k\alpha\le\int|\Real G|^p\dd m .
\end{equation}
Take $0<\alpha<1$ and put
\[
 Z=\one_S+\ii H\one_S,\qquad a=e^{\ii\pi\alpha},\qquad
 Q=\frac{1-\overline a\, e^{\ii\pi Z}}{e^{\ii\pi Z}-\overline a}.
\]
Then $|Q|=1$ and $S=Q^{-1}(A)$ up to null sets, where
$A=\{\Real z<-\Real a\}$ on the circle. In fact $u=e^{\ii\pi Z}$ is
real on the boundary, negative precisely on $S$, and
\[
 (\Real Q+\Real a)|u-\overline a|^2=2(\Imag a)^2u .
\]

For entire $F,B$ we have
$\int F(z)B(Q(z))\dd m(z)=F(0)B(0)$. To justify this, approximate
$\one_S$ by real parts of entire functions taking the closed disk into
the strip $0\le\Real Z\le1$ with real center values. Start with the
continuous functions $\min\{1,n(\eta-|\Imag G-1|)_+\}$. Approximate
uniformly on the circle by real parts of entire functions, add the
error bound and divide by one plus twice the error bound. Apply the
maximum principle and remove the imaginary constant at the center.
The real parts converge in $L^2$, hence so do the imaginary parts.
Take an almost everywhere converging subsequence. The maps defining
$Q$ take this strip into the closed disk, and the images of the center
values tend to zero. The analytic mean value theorem and dominated
convergence prove the identity. Taking $F=1$ and approximating
continuous real observables by real parts of entire functions shows
that $Q$ preserves $m$.

Write $\E[G\mid Q]=(U+\ii V)\circ Q$. The mixed moments give
$\int (U+\ii V)z^n\dd m=0$ for all $n\ge0$, so $V=HU$ and both
means are zero. Conditional expectation gives
$\int |U|^p\dd m\le\int|\Real G|^p\dd m$ and $|V-1|\le\eta$ on $A$.
Set $s^2=(1-\Real a)/(1+\Real a)$ with $s>0$. The map $z_s$ carries
$(-1,1)$ onto $A$, and $(\pi/s)\alpha=\int_{-1}^1w_s(x)\dd x\le2$.
The pair $(w_s U(z_s),w_s V(z_s))$ belongs to the line graph by the
real weighting argument above. Its second coordinate is within
$\eta+s^2$ of one on $(-1,1)$. Correct it there, at cost in the first
coordinate's norm at most $B_p2^{1/p}(\eta+s^2)$, using
$\HH^2=-\mathrm{Id}$. Here $B_p$ denotes the nonsharp strong bound
from this appendix. Thus
\[
 2^{1/p}\bigl(\kappa^{1/p}-B_p(\eta+s^2)\bigr)
 \le \left(\frac{\pi}{s}\int|\Real G|^p\dd m\right)^{1/p}.
\]
Since $s\to0$ as $\alpha\to0$, choose $\eta$ and $b$ small enough
that the parenthesis is at least $k^{1/p}$. This proves
\eqref{eq:small-band}.

\paragraph{Removing the size restriction.}
Let $\psi$ be continuous with values in $[0,k]$, equal to $k$ on
$|y-1|\le\eta/2$, zero on $|y-1|\ge\eta$, and linear in between.
For $L(z)=\psi(\Imag z)-|\Real z|^p$ we know $\int L(G)\dd m\le0$
whenever the band has measure less than $b$. Choose an open arc $E$
with $0<m(E)<b$ and continuous cutoffs supported in $\overline E$,
zero off $E$, tending to $\one_E$. Approximate these uniformly by real
trigonometric polynomials $b_j$ with errors tending to zero. For
fixed $G$, the tests $b_j(z)G(wz^{N_j})$ have their bands contained in
$E$ for all large $j$ uniformly in $|w|=1$. Here $N_j$ exceeds the
degree of $b_j$. The additional angle argument above, followed by
dominated convergence, gives $m(E)\int L(G)\dd m\le0$ since $L(0)=0$.
Consequently $k\,m\{|\Imag G-1|<\eta/2\}\le\int|\Real G|^p\dd m$
without any size restriction. Taking $k$ within $\delta$ of $\kappa$
gives \eqref{eq:near}. The case $\kappa=0$ is immediate.

\paragraph{Minima and operator norms.}
For existence the Lean argument uses
\[
 \left|\frac{x+y}{2}\right|^p+\left|\frac{x-y}{2}\right|^p
   \le\frac{|x|^p+|y|^p}{2},
\]
by the parallelogram identity and the power $p/2\ge1$.
Feasibility of the midpoint makes a minimizing sequence Cauchy.
The strong estimate preserves the constraint in the limit. The same
inequality proves uniqueness. The change of input $x\mapsto2x-1$
divides the cost by two. This gives \eqref{eq:primal} on $(0,1)$,
including the optimal coefficient, by \code{primal\_minima} and
\code{sharp\_weak\_norms}. The two line suprema over thresholds for
the optimizer are checked in \code{Optimum.attains\_weak}.

\paragraph{Duality.}
For two regular tests $P,Q$, the product on the line has zero integral.
Indeed $(z_1-1)^2=-4 w_1 z_1$, so after the change of variables it is
enough to average
\[
   -4z\,\frac{P(z)}{z-1}\frac{Q(z)}{z-1}.
\]
This function is continuous on the closed disk by the divided differences
at $1$, analytic in the open disk and zero at $0$. The imaginary part of
the identity gives skewness. Each trace belongs to $L^r$ for every $r>1$.
Passing to the graph closures in the two coordinates successively gives
skewness at conjugate exponents. For $V=\HH U$ in the $L^q$ graph,
testing against $|V|^{q-2}V$ in $L^p$ gives
$\norm V_q\le B_p\norm U_q$. This proves the extension at $q$ by density.

For the variation in Section~\ref{sec:dual}, put $J_p(x)=\sgn(x)|x|^{p-1}$.
If $W=X_*+tU$ is feasible for all real $t$, then
\[
 \int X_* J_p(W)\le\norm{X_*}_p\norm W_p^{p-1}
                  \le\norm W_p^p=\int W J_p(W).
\]
For $0<t<1$ this gives $\int U J_p(W)\ge0$. Dominate the integrand
by $|U|(|X_*|+|U|)^{p-1}$ and let $t\downarrow0$. Replacing $U$ by
$-U$ gives equality at zero. Thus \code{Optimum.stationary} supplies
the variation without differentiating an integral. Taking
$v=\one_{I^c} J_q(G_0)$ in the argument of Section~\ref{sec:dual}
gives the required support. The dual minimum follows by scaling.
For uniqueness the integrated gap in strict midpoint convexity vanishes.

\paragraph{General principal values.}
For $1<s<\infty$ take $X\in L^s(\R)$ and $Y$ its output in the line
graph. Write $P_r(t)+\ii Q_r(t)=1/(r-\ii t)$, $r>0$. These are regular
tests, as are their translates, since $1/(r-\ii t)=(1-z_{1/r}(t))/(2r)$.
Skewness and $\int P_r=\pi$ give
\[
 \left|\int_{|t|>r}\frac{-X(x+t)}{t}\dd t-\pi Y(x)\right|
 \le A_X(r)+A_Y(r),\qquad
 A_f(r)=\int |f(x+t)-f(x)|P_r(t)\dd t .
\]
Indeed $Q_r(t)-\one_{\{|t|>r\}}/t$ is odd and bounded in modulus by $P_r$.
For $|t|\ge4r$ we have $P_r(t)\le P_{4r}(t)/2$. Hence
$A_f(r)\le b(r)+A_f(4r)/2$ with $b(r)$ eight times the average of
$|f-f(x)|$ on $[x-4r,x+4r]$. At a Lebesgue point choose $d>0$ so that
$b(r)<\eps/2$ on $(0,d)$. Since $A_f$ is bounded on $[d,4d]$ by
$4A_f(d)$, iteration gives $A_f(r)\le\eps+C\sqrt r$ on $(0,d)$.
Thus \code{pv\_iff\_pointwise} identifies the graph with the a.e.\
principal value. In \code{Statement}, \code{pointwise\_minima} uses
this definition and \code{p\_three} gives the case $p=3$.

\paragraph{Smoothing and variance.}
The formal proof of Section~\ref{sec:limit} uses a variant. It first
cuts off $U_h+\kappa$ outside a disk of radius $R+3$. For $|z|\le R+1$
the lost step is bounded by a constant times
$\int K_h(t)|t|^{p+3}\dd t=O(h^{p+3})$. It smooths with the normalized
kernel $(s^2-|z|^2)_+^3$, fixing $s$ before choosing $h$. A small
positive quadratic correction gives local supports by real parts of
holomorphic polynomials. The circle mean inequality follows by a maximum
argument after averaging over rotations. To verify the variance, the
code integrates $z^2/\sinh(\pi z/2)$ around rectangles of height two
centered at zero, with the singularity at zero removed.

\paragraph{Main statements.}
In \code{Main}, \code{four\_constants} takes the supremum of the ratios
in Section~\ref{sec:introduction}. The theorems \code{three\_minima},
\code{three\_unique} and \code{attainment} use the same principal value
convention as \code{four\_constants}. The distribution coefficient
$\kappa^{-1}$ is the least admissible one by
\code{distribution\_minimum}. The estimate \eqref{eq:strength} is
\code{sharp\_mean\_corrected} in \code{Sharp}.

\clearpage
\paragraph{Guide to the checked steps.}
The project uses Lean 4.37.1 and mathlib v4.37.1. All module names in
the table are relative to \code{HilbertWeak}. Start with \code{interval\_formula}
in \code{Public}. Its statement uses only Lean and mathlib definitions.

\begin{center}
\small
\begin{tabular}{@{}l p{0.53\linewidth}@{}}
\toprule
Modules & Checked steps\\
\midrule
\code{Amplitude}, \code{Rotation} & Approximation of amplitudes and
averaging in a second angle.\\
\code{Radial}, \code{Chart}, \code{Angle} & Taylor approximation,
the logarithmic map and change of variables.\\
\code{StripLimit}, \code{Growth}, \code{Band} & Dominated convergence,
integrability for all Borel rules and \eqref{eq:near} to \eqref{eq:input}.\\
\code{Discrete}, \code{Kernel} & Order, comparison, limits and reflection.\\
\code{Power}, \code{Secant}, \code{Variance} & Cost monotonicity, mass,
moments and the exact variance of $K_h$.\\
\code{Stopping} & Borel stopping rule and Proposition~\ref{prop:barrier}.\\
\code{Bump}, \code{Mollify} & Explicit compact kernel and commutation
of smoothing with $P_h$.\\
\code{Truncate}, \code{Jets} & Tail error and harmonic supports.\\
\code{Circle}, \code{Analytic} & Mean inequality by rotations and
construction of the minorant.\\
\code{Boundary}, \code{Equivalence} & Scaling, $L^p$ limits and equivalence
of the inequalities above.\\
\code{PowerSupport}, \code{LocalSupport} & Harmonic supports
and a maximum principle with variable radii.\\
\code{Strong}, \code{Complete}, \code{Graph} & Strong estimate,
existence, uniqueness, linearity and rotation.\\
\code{Fourier}, \code{Level} & Fourier multiplier in both directions,
and correction on a band.\\
\code{Cayley}, \code{Disk}, \code{Rescale} & Change of measure, analytic
moments and changes of scale.\\
\code{LineNorm}, \code{LineTransfer} & Weighted integrals and passage
to the line for regular tests.\\
\code{Window}, \code{LineGraph} & Density, extension and the
real weight for centered pairs.\\
\code{Translate}, \code{Subtraction} & Translation and divided differences.\\
\code{PrincipalValue} & Evaluation of the principal value on the test domain.\\
\code{Projection} & Conditional expectations and moment identities.\\
\code{StripApprox}, \code{StripDisk}, \code{Inner} & Construction of the inner function.\\
\code{Interval}, \code{Arc}, \code{SmallBand} & Compression and correction on the line.\\
\code{Localize}, \code{Bridge} & Removal of the size restriction.\\
\code{Minimize}, \code{Affine} & Existence, stability and change of interval.\\
\code{Primal}, \code{Sharp} & Both primal minima and the four norms.\\
\code{Products}, \code{Skew} & Product integrals and skewness.\\
\code{Norming}, \code{DualBound} & Strong bound at the conjugate exponent.\\
\code{Variation}, \code{Support} & Stationarity, support and mass.\\
\code{Duality}, \code{Strict} & The dual minimum and its uniqueness.\\
\code{Endpoint}, \code{Main} & The case $p=2$ and Theorem~\ref{thm:main}.\\
\code{Poisson}, \code{Decay}, \code{Lebesgue} & Poisson approximation at Lebesgue points.\\
\code{Remainder}, \code{Pointwise} & Truncation errors and principal values.\\
\code{Statement} & Sharp constants using the pointwise definition.\\
\code{Indicator}, \code{Exterior} & Cancellation and a local Lipschitz bound.\\
\code{Midpoint}, \code{LocalGap} & Strict comparison for $p>2$.\\
\code{Transport}, \code{Intervals} & Normalization on general intervals.\\
\code{Trials} & Two bounds from admissible tests.\\
\code{Public} & Interval formula in standard mathlib notation.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\paragraph{Verification.}
From the directory \code{anc/} run \code{lake exe cache get}, then
\code{lake build}. To print the principal statements and check their
dependencies, run \code{lake env lean Audit.lean}. The selected proofs
depend only on \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The alternate proof covers Theorem~\ref{thm:main}.
The theorems \code{sharp\_lt\_block} and \code{sharp\_lt\_integral}
give the strict comparisons in Corollary~\ref{cor:gap}.
For the costs and mass on a general bounded open interval see
\code{interval\_minima}. See \code{cubic\_minimum} for $p=3$ on $(-1,1)$.
The implication \eqref{eq:numtest} is \code{trial\_bounds}.
The formula for the local integral constant, the admissibility of the
specific tests in Appendix~\ref{sec:numeric} and the numerical enclosures
are outside the formalization.

\paragraph{Use of AI.}
OpenAI ChatGPT and Codex were used for mathematical development,
proof checking in natural language, drafting the article and preparing
the Lean and numerical code. The formal and numerical checks have the
separate scopes described above.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{Ban}
R.~Ba\~nuelos, The foundational inequalities of D.~L.~Burkholder and
some of their ramifications, \emph{Illinois J. Math.} \textbf{54}
(2010), 789--868. \doi{10.1215/ijm/1336049979}. See also \arxiv{1012.4850v2}.

\bibitem{BHV}
R.~Ba\~nuelos, M.~Hormozi and A.~Volberg,
Sharp weak-type $(p,p)$ inequalities for Riesz transforms, $1\le p\le2$,
preprint, 2026. \arxiv{2611.19539v1}.

\bibitem{Car}
E.~Carneiro, M.~K.~Das, A.~Florea, A.~V.~Kumchev, A.~Malik,
M.~B.~Milinovich, C.~Turnage-Butterbaugh and J.~Wang,
Hilbert transforms and the equidistribution of zeros of polynomials,
\emph{J. Funct. Anal.} \textbf{281} (2021), 109199.
\doi{10.1016/j.jfa.2021.109199}.

\bibitem{CGR}
I.~Chalendar, S.~R.~Garcia, W.~T.~Ross and D.~Timotin,
An extremal problem for characteristic functions,
\emph{Trans. Amer. Math. Soc.} \textbf{368} (2016), 4115--4135.
\doi{10.1090/tran/6446}.

\bibitem{CLM}
L.~Colzani, E.~Laeng and L.~Monz\'on, Variations on a theme of
Boole and Stein--Weiss, \emph{J. Math. Anal. Appl.} \textbf{363}
(2010), 225--229. \doi{10.1016/j.jmaa.2009.08.017}.

\bibitem{Davis}
B.~Davis, On the weak type $(1,1)$ inequality for conjugate functions,
\emph{Proc. Amer. Math. Soc.} \textbf{44} (1974), 307--311.
\doi{10.1090/S0002-9939-1974-0348381-6}.

\bibitem{GO}
T.~Ga\l{}\k{a}zka and A.~Os\k{e}kowski,
Sharp $L^p\to L^{q,\infty}$ estimates for the Hilbert transform,
\emph{J. Math. Soc. Japan} \textbf{76} (2024), 111--124.
\doi{10.2969/jmsj/89668966}.

\bibitem{Graf}
L.~Grafakos, \emph{Classical Fourier Analysis}, 3rd ed.,
Graduate Texts in Mathematics 249, Springer, 2014.
\doi{10.1007/978-1-4939-1194-3}.

\bibitem{HKV}
B.~Hollenbeck, N.~J.~Kalton and I.~E.~Verbitsky,
Best constants for some operators associated with the Fourier and
Hilbert transforms, \emph{Studia Math.} \textbf{157} (2003),
237--278. \doi{10.4064/sm157-3-2}.

\bibitem{Jan}
P.~Janakiraman, Best weak-type $(p,p)$ constants, $1\le p\le2$,
for orthogonal harmonic functions and martingales,
\emph{Illinois J. Math.} \textbf{48} (2004), 909--921.
\doi{10.1215/ijm/1258131059}.

\bibitem{Arb}
F.~Johansson, Arb: efficient arbitrary-precision midpoint-radius
interval arithmetic, \emph{IEEE Trans. Comput.} \textbf{66}
(2017), 1281--1292. \doi{10.1109/TC.2017.2690633}.

\bibitem{Katz}
Y.~Katznelson, \emph{An Introduction to Harmonic Analysis},
3rd ed., Cambridge University Press, 2004.
\doi{10.1017/CBO9781139165372}.

\bibitem{Ose}
A.~Os\k{e}kowski, Sharp inequalities for Riesz transforms,
\emph{Studia Math.} \textbf{222} (2014), 1--18.
\doi{10.4064/sm222-1-1}.

\bibitem{OY}
A.~Os\k{e}kowski and I.~Yaroslavtsev, The Hilbert transform and
orthogonal martingales in Banach spaces, \emph{Int. Math. Res. Not.}
\textbf{2021} (2021), 11670--11730. \doi{10.1093/imrn/rnz187}.
See also \arxiv{1805.03948v2}.
\end{thebibliography}
\end{document}